\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\gb}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ce}[1]{\lceil #1\rceil}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\title{Proof of Cigler's divisibility conjectures for sums of Gaussian binomial coefficients}
\hypersetup{pdftitle={Proof of Cigler's divisibility conjectures for sums of Gaussian binomial coefficients},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 25 December 2026}
\maketitle
\begin{abstract}
Cigler conjectured that certain alternating sums of Gaussian binomial coefficients in the base $q^{2^k}$ or $q^p$, where $p$ is a prime, are divisible in $\mathbb Z[q]$ by explicit products of $\lfloor (n+1)/2\rfloor$ factors $1-q^i$, and that similar sums with positive signs in the base $q^{2p}$, where $p$ is odd, are divisible by products of $n$ factors $1+q^i$. We prove these conjectures, and we extend them to the bases $q^N$ and, for odd $N$, $q^{2N}$. The proof determines for each cyclotomic polynomial a lower bound for its multiplicity by means of $q$-differences. The results are formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $\gb nj_Q$ be the Gaussian binomial coefficient in the base $Q$. Gauss proved that
\[
 \sum_{j=0}^{2n}(-1)^j\gb{2n}j_q=(1-q)(1-q^3)\cdots(1-q^{2n-1}).
\]
Cigler \cite{c1,c2} studied what remains of this identity if powers of $q$ are inserted and if the base $q$ is replaced by a power of $q$. For a prime $p$ let $V_p(k)$ be the largest power of $p$ that divides $k$. The following statements were conjectured in \cite{c1}.
\begin{itemize}
\item[(C1)] For $r,m,k,n\ge0$ the sum $\sum_{j=0}^n(-1)^jq^{rj^2+mj}\gb nj_{q^{2^k}}$ is divisible by $\prod_{j=1}^{\fl{(n+1)/2}}(1-q^{2j-1})$.
\item[(C2)] For $r,m,n\ge0$ and a prime $p$ the sum $\sum_{j=0}^n(-1)^jq^{rj^2+mj}\gb nj_{q^p}$ is divisible by $\prod_{j=1}^{\fl{(n+1)/2}}\bigl(1-q^{(2j-1)/V_p(2j-1)}\bigr)$.
\item[(C3)] For $m,n\ge0$ and an odd prime $p$ the sum $\sum_{j=0}^nq^{(2m+1)j}\gb nj_{q^{2p}}$ is divisible by $\prod_{k=1}^{n}\bigl(1+q^{k/V_p(k)}\bigr)$.
\end{itemize}
Here and below divisibility is meant in $\Z[q]$. The statements (C1), (C2), and (C3) are the divisibility parts of Conjectures 3.1, 3.3, and 3.4 of \cite{c1}. In \cite{c2} the cases $r=0$ of (C1) and (C2), and (C3), are Conjectures 2.1, 2.2, and 2.3. For $r=0$ and the base $q$, (C1) is proved in \cite[Theorem~3.1]{c1}.

We prove these statements in a more general form. For positive integers $N$ and $k$ let $u_N(k)$ be the largest divisor of $k$ that is coprime to $N$.

\begin{theorem}\label{thm:main}
Let $r,m,n\ge0$ and $N\ge1$.
\begin{enumerate}
\item[(a)] The product $\displaystyle\prod_{j=1}^{\fl{(n+1)/2}}\bigl(1-q^{u_N(2j-1)}\bigr)$ divides $\displaystyle\sum_{j=0}^n(-1)^jq^{rj^2+mj}\gb nj_{q^N}$.
\item[(b)] If $N$ is odd, then $\displaystyle\prod_{k=1}^{n}\bigl(1+q^{u_N(k)}\bigr)$ divides $\displaystyle\sum_{j=0}^nq^{2rj^2+(2m+1)j}\gb nj_{q^{2N}}$.
\end{enumerate}
\end{theorem}

We have $u_{2^k}(2j-1)=2j-1$ for $k\ge0$ and $u_p(k)=k/V_p(k)$ for a prime $p$. This gives the following corollary.

\begin{corollary}
The statements (C1), (C2), and (C3) are true.
\end{corollary}

For example, for $N=n=3$, $r=0$, and $m=1$ the product in (a) is $(1-q)^2$, and
\[
 \sum_{j=0}^3(-1)^jq^j\gb3j_{q^3}=(1-q)^2(1+q+2q^2+2q^3+q^4+q^5+q^6).
\]
We computed the greatest common divisor of the sums for $r=0$ and $0\le m\le3$. In part (a) for $N\le6$ and $n\le6$, and in part (b) for $N\in\{1,3,5\}$ and $n\le5$, it is equal to the product in Theorem~\ref{thm:main}, up to the sign. So in these cases the product cannot be improved for all $m$ at once.

The papers \cite{c1,c2} contain other conjectures, which we do not treat here: that the quotient in (C1) has nonnegative coefficients for $r=0$ and $m=1$, limits of the quotients at roots of unity, and values of the quotient in (C3). Sawin \cite{sawin} and Stanton \cite{stanton} proved other statements that Cigler had conjectured in this context.

Schultz and Walker \cite{sw} studied the divisibility of sums $\sum_j\zeta^jP(j)q^{zj}\gb nj_q$ by powers of one cyclotomic polynomial, where $\zeta$ is a root of unity, $P$ is a polynomial, and $z\ge0$ is an integer. We do not know of a place where their theorem is related to Cigler's conjectures, but for $r=0$ the multiplicities in Proposition~\ref{prop:local} below can also be deduced from \cite[Theorem~1.1]{sw}. In part (a), for example, one replaces $q$ by $q^N$ and interpolates between the exponents $z$. Let $\Phi_d(q)$ be the cyclotomic polynomial and $K$ the required exponent. If $m=m_0+ds$, then $q^{mj}=q^{m_0j}\bigl(1+(q^d-1)\bigr)^{sj}$, so modulo $\Phi_d(q)^K$ the sum is a polynomial in $s$ with coefficients in $\mathbb Q[q]/(\Phi_d(q)^K)$. By \cite{sw} it vanishes for the infinitely many $s$ for which $m$ is a nonnegative multiple of $N$. Part (b) is similar. The proof below does not use \cite{sw}. It is elementary, and it includes the quadratic exponents.

\section{\texorpdfstring{$q$}{q}-differences}
Let $R$ be a commutative ring and $Q\in R$. For a function $f$ from the nonnegative integers to $R$ let $(Ef)(j)=f(j+1)$, and let
\[
 \Delta_0f=f(0),\qquad \Delta_{n+1}f=\Delta_n(Ef)-Q^n\Delta_nf.
\]
So $\Delta_nf$ is the value of $(E-Q^{n-1})\cdots(E-Q)(E-1)f$ at $0$. By induction on $n$ one proves the formulas
\begin{align}
 \Delta_nf&=\sum_{j=0}^n(-1)^{n-j}Q^{\binom{n-j}2}\gb nj_Qf(j),\label{eq:explicit}\\
 \Delta_n(fg)&=\sum_{i=0}^n\gb ni_Q\,\Delta_i(f)\,\Delta_{n-i}(E^ig).\label{eq:leibniz}
\end{align}
We have $\binom{n-j}2=\binom n2-(n-1)j+\binom j2$. If $Q$ is invertible, then \eqref{eq:explicit} gives, for $x,y\in R$,
\begin{equation}\label{eq:sum}
 \sum_{j=0}^n(-x)^jy^{\binom j2}\gb nj_Q=(-1)^nQ^{-\binom n2}\,\Delta_n\Bigl(j\mapsto(xQ^{n-1})^j(yQ^{-1})^{\binom j2}\Bigr).
\end{equation}

Let $\pi\in R$ and $e\ge1$. In this section we assume that
\begin{equation}\label{eq:setup}
 \pi\mid Q^k-1\ \text{ if }e\mid k,\qquad\qquad \pi\mid\gb nk_Q\ \text{ if }(n\bmod e)<(k\bmod e).
\end{equation}
We say that $f$ has \emph{level} $t\ge0$ if $\pi^{\ce{(\fl{k/e}+t)/2}}$ divides $\Delta_kf$ for all $k\ge0$. Since $\Delta_k(Ef)=\Delta_{k+1}f+Q^k\Delta_kf$, the function $Ef$ has level $t$ if $f$ has level $t$.

\begin{lemma}\label{lem:closure}
\begin{enumerate}
\item[(a)] If $f$ has level $s$ and $g$ has level $t$, then $fg$ has level $s+t$.
\item[(b)] If $x\equiv Q^i\pmod\pi$ for some $i\ge0$, then $j\mapsto x^j$ has level $0$.
\item[(c)] If $z\equiv1\pmod\pi$, then $j\mapsto z^{\binom j2}$ has level $0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Consider the term with index $i$ in \eqref{eq:leibniz} for $\Delta_k(fg)$. Let $a=\fl{i/e}$ and $b=\fl{(k-i)/e}$. The term is divisible by $\pi^{\ce{(a+s)/2}+\ce{(b+t)/2}}$, and the exponent is at least $\ce{(a+b+s+t)/2}$. If $a+b=\fl{k/e}$, this is sufficient. Otherwise $a+b=\fl{k/e}-1$ and $(k\bmod e)<(i\bmod e)$, and $\gb ki_Q$ contributes another factor $\pi$.

(b) By induction $\Delta_k(j\mapsto x^j)=\prod_{i'=0}^{k-1}(x-Q^{i'})$. Among any $e$ consecutive factors one is divisible by $\pi$, so the product is divisible by $\pi^{\fl{k/e}}$.

(c) Let $g(j)=z^j-1$ and $h(j)=z^{\binom j2}$. Then $\Delta_0g=0$. For $k\ge1$ we have
\[
 \Delta_kg=\prod_{i=0}^{k-1}(z-Q^i)-\prod_{i=0}^{k-1}(1-Q^i)=\prod_{i=0}^{k-1}(z-Q^i),
\]
which is divisible by $\pi^{\ce{k/e}}$, because the factors with $e\mid i$ are divisible by $\pi$. Since $\ce{k/e}\ge\ce{(\fl{k/e}+1)/2}$ for $k\ge1$, the function $g$ has level $1$. Since $Eh=h+gh$, we have
\[
 \Delta_{k+1}h=\Delta_k(Eh)-Q^k\Delta_kh=\Delta_k(gh)+(1-Q^k)\Delta_kh.
\]
We show by induction on $k$ that $\pi^{\ce{(\fl{k/e}+1)/2}}$ divides $\Delta_{k+1}h$. This implies that $h$ has level $0$, because $\fl{(k+1)/e}\le\fl{k/e}+1$. The proof of (a) uses only differences of order at most $k$, so by the induction hypothesis $\Delta_k(gh)$ has the required divisibility. The second term is $0$ for $k=0$. For $k\ge1$ the induction hypothesis says that $\pi^{\ce{(\fl{(k-1)/e}+1)/2}}$ divides $\Delta_kh$. If $e\nmid k$, then $\fl{(k-1)/e}=\fl{k/e}$, and this is sufficient. If $e\mid k$, then the exponent is $\ce{(k/e)/2}$, and $1-Q^k$ contributes another factor $\pi$.
\end{proof}

\begin{lemma}\label{lem:base}
The function $j\mapsto A^jQ^{\binom j2}$ has level $0$ in the following two cases.
\begin{enumerate}
\item[(a)] $A=1$ and $e$ is odd.
\item[(b)] $A=-b$, where $Q=b^2$ and $b^{ek}\equiv-1\pmod\pi$ for all odd $k$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $D_k$ be the difference $\Delta_k$ of this function. We have $D_0=1$, $D_1=A-1$, and
\[
 D_{k+2}=(A-1)Q^{k+1}D_{k+1}+AQ^k(Q^{k+1}-1)D_k .
\]
In case (a) it follows that $D_k=0$ for odd $k$, and that $D_{2l}$ is the product of $\prod_{i=1}^l(Q^{2i-1}-1)$ and a power of $Q$. In case (b) it follows that $D_k=(-1)^kb^{\binom k2}\prod_{i=1}^k(1+b^i)$. In both cases a factor is divisible by $\pi$ if its exponent, $2i-1$ or $i$, is an odd multiple of $e$. In case (a) every odd multiple of $e$ is odd. So the number of these factors is the number of odd multiples of $e$ that are at most $k$, and this number is $\ce{\fl{k/e}/2}$.
\end{proof}

\begin{lemma}\label{lem:main}
Suppose that $j\mapsto A^jQ^{\binom j2}$ has level $0$. Let $c\ge0$, $x=A^cx'$ with $x'\equiv Q^i\pmod\pi$ for some $i\ge0$, and $y=Q^cz$ with $z\equiv1\pmod\pi$. Then $j\mapsto x^jy^{\binom j2}$ has level $0$.
\end{lemma}
\begin{proof}
The function is the product of $c$ copies of $j\mapsto A^jQ^{\binom j2}$ and the functions $j\mapsto x'^j$ and $j\mapsto z^{\binom j2}$. The claim follows from Lemma~\ref{lem:closure}.
\end{proof}

\section{Cyclotomic polynomials}
Let $\Phi_D=\Phi_D(q)$ be the $D$-th cyclotomic polynomial.

\begin{proposition}\label{prop:local}
Let $r,m,n\ge0$ and $N\ge1$.
\begin{enumerate}
\item[(a)] If $d$ is odd and coprime to $N$, then $\Phi_d^{\ce{\fl{n/d}/2}}$ divides $\sum_{j=0}^n(-1)^jq^{rj^2+mj}\gb nj_{q^N}$.
\item[(b)] If $N$ is odd and $h\ge1$ is coprime to $N$, then $\Phi_{2h}^{\ce{\fl{n/h}/2}}$ divides $\sum_{j=0}^nq^{2rj^2+(2m+1)j}\gb nj_{q^{2N}}$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $D$ be the index of the cyclotomic polynomial, let $K$ be the exponent in the claim, and let $R=\Z[q]/(\Phi_D^K)$. It is sufficient to prove that $\pi^K$ divides the sum in $R$, where $\pi$ is the image of $\Phi_D$. Since $q^D-1$ is a multiple of $\pi$, it is nilpotent in $R$, and $q$ is a unit. We have $q^a\equiv q^b\pmod\pi$ for all integers $a\equiv b\pmod D$.

Let $Q=q^M$, where $M=N$ in (a) and $M=2N$ in (b), and let $e=d$ in (a) and $e=h$ in (b). Then $\Phi_D\mid Q^k-1$ if and only if $D\mid Mk$, that is, $e\mid k$. This implies \eqref{eq:setup}. For the second part of \eqref{eq:setup} let $k\le n$ and write $\gb nk_Q=\prod_{i=1}^k(Q^{n-k+i}-1)/(Q^i-1)$. The polynomials $Q^i-1$ have only simple roots, so the multiplicity of $\Phi_D$ in $\gb nk_Q$ is $\fl{n/e}-\fl{(n-k)/e}-\fl{k/e}$. This is $1$ if $(n\bmod e)<(k\bmod e)$, and $0$ otherwise.

(a) We have $rj^2+mj=(r+m)j+2r\binom j2$. By \eqref{eq:sum} the sum is, up to a unit, equal to $\Delta_n$ of the function $j\mapsto x^jy^{\binom j2}$ with $x=q^{r+m}Q^{n-1}$ and $y=q^{2r}Q^{-1}$. We choose $c\ge0$ with $N(c+1)\equiv2r\pmod d$. Then $y=Q^cz$ with $z=q^{2r-N(c+1)}\equiv1\pmod\pi$. Since $N$ is invertible modulo $d$, there is an $i\ge0$ with $x\equiv Q^i\pmod\pi$. We apply Lemma~\ref{lem:main} with $A=1$ and Lemma~\ref{lem:base}(a).

(b) Let $b=q^N$ and $A=-b$. For odd $k$ we have $b^{hk}=(q^h)^{Nk}\equiv-1\pmod\pi$, because $q^h\equiv-1\pmod\pi$ and $Nk$ is odd. So Lemma~\ref{lem:base}(b) applies. We have $2rj^2+(2m+1)j=(2r+2m+1)j+4r\binom j2$. By \eqref{eq:sum} the sum is, up to a unit, equal to $\Delta_n$ of $j\mapsto x^jy^{\binom j2}$ with $x=-q^{2r+2m+1}Q^{n-1}$ and $y=q^{4r}Q^{-1}$. We choose $t\ge0$ with $N(t+1)\equiv r\pmod h$, and we set $c=2t+1$. Then $y=Q^cz$ with $z=q^{4r-4N(t+1)}\equiv1\pmod\pi$. Since $c$ is odd, $x'=A^{-c}x=q^{a}$ with $a=2r+2m+1+2N(n-1)-Nc$. The integer $a$ is even, and it can be negative. We choose $i\ge0$ with $Ni\equiv a/2\pmod h$. Then $2Ni\equiv a\pmod{2h}$, so $x'\equiv Q^i\pmod\pi$, and Lemma~\ref{lem:main} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Different cyclotomic polynomials are irreducible and not associated in the factorial ring $\Z[q]$. So it is sufficient to compare the multiplicity of each cyclotomic polynomial in the product with Proposition~\ref{prop:local}.

(a) We have $q^k-1=\prod_{d\mid k}\Phi_d$. If $\Phi_d$ divides a factor of the product, then $d$ divides $u_N(2j-1)$ for some $j$, so $d$ is odd and coprime to $N$. For such $d$ the multiplicity is the number of $j\le(n+1)/2$ with $d\mid2j-1$. This is the number of odd multiples of $d$ that are at most $n$, which is $\ce{\fl{n/d}/2}$.

(b) We have $1+q^k=\prod_D\Phi_D$, where $D$ runs through the divisors of $2k$ that do not divide $k$. These are the numbers $D=2h$ for which $h\mid k$ and $k/h$ is odd. If $\Phi_D$ divides a factor of the product, then $D=2h$, where $h$ divides $u_N(k)$ for some $k$, so $h$ is coprime to $N$. For such $h$, the number $u_N(k)$ is an odd multiple of $h$ if and only if $k$ is an odd multiple of $h$, because $k/u_N(k)$ is odd. So the multiplicity is the number of odd multiples of $h$ that are at most $n$, which is $\ce{\fl{n/h}/2}$.
\end{proof}

We also checked Theorem~\ref{thm:main} by computer for $r\le2$, $m\le3$, $N\le6$, and $n\le6$ in part (a), and for the odd $N\le5$ and $n\le5$ in part (b).

\section{The formal proof}
The Lean files are in the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}, commit \texttt{b9f87dc08fce8c2de0265bfc6065bb3c92eec43a}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. The statements (C1), (C2), and (C3) are the following theorems, with some symbols written in ASCII.
{\scriptsize
\begin{verbatim}
theorem cigler_two_pow (k r m n : Nat) :
  prod j in range ((n + 1) / 2), (1 - (X : Z[X]) ^ (2 * j + 1)) |
    sum j in range (n + 1), (-1) ^ j * X ^ (r * j ^ 2 + m * j) * gb (X ^ 2 ^ k) n j

theorem cigler_prime {p : Nat} (hp : p.Prime) (r m n : Nat) :
  prod j in range ((n + 1) / 2),
      (1 - (X : Z[X]) ^ ((2 * j + 1) / p ^ (2 * j + 1).factorization p)) |
    sum j in range (n + 1), (-1) ^ j * X ^ (r * j ^ 2 + m * j) * gb (X ^ p) n j

theorem cigler_two_prime {p : Nat} (hp : p.Prime) (hp2 : p /= 2) (m n : Nat) :
  prod k in range n, (1 + (X : Z[X]) ^ ((k + 1) / p ^ (k + 1).factorization p)) |
    sum j in range (n + 1), X ^ ((2 * m + 1) * j) * gb (X ^ (2 * p)) n j
\end{verbatim}
}
Here \texttt{gb Q n k} is the Gaussian binomial coefficient, defined by its Pascal recursion. The theorem \path{gb_mul_prod} is the quotient formula. Theorem~\ref{thm:main} is a special case of the theorems \path{alt_dvd} and \path{pos_dvd}, in which $u_N(k)$ is replaced by any divisor of $k$ that is coprime to $N$ (with an odd cofactor in the second theorem). The file \path{Check/QDiv.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.

We searched for earlier proofs on 25 December 2026 (arXiv, Zenodo, GitHub, and the web) and did not find any. The only paper that cites \cite{c2} according to OpenAlex is \cite{stanton}, which proves a different conjecture.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.


\begin{thebibliography}{9}
\bibitem{c1} J.~Cigler, \emph{Some elementary results and conjectures about $q$-Newton binomials}, preprint, 2015. \url{https://homepage.univie.ac.at/johann.cigler/preprints/qBinomial.pdf}.
\bibitem{c2} J.~Cigler, \emph{Elementary observations on Rogers-Szeg\"o polynomials}, \href{https://arxiv.org/abs/1602.07850v2}{arXiv:1602.07850v2}, 2016.
\bibitem{lean} L.~de~Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and programming language}, in \emph{Automated Deduction, CADE 28}, Lecture Notes in Comput.\ Sci., vol.~12699, Springer, 2021, pp.~625--635. \url{https://doi.org/10.1007/978-3-030-79876-5_37}.
\bibitem{mathlib} The mathlib community, \emph{The Lean mathematical library}, in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)}, ACM, 2020, pp.~367--381. \url{https://doi.org/10.1145/3372885.3373824}; \href{https://arxiv.org/abs/1910.09336}{arXiv:1910.09336}.
\bibitem{sawin} W.~Sawin, answer to the question \emph{Is there a $q$-L'Hospital's Rule?} by J.~Cigler, MathOverflow, 2015. \url{https://mathoverflow.net/questions/212926}.
\bibitem{sw} A.~Schultz and R.~Walker, \emph{A generalization of the Gaussian formula and a $q$-analog of Fleck's congruence}, J.\ Number Theory \textbf{133} (2013), no.~11, 3717--3738. \url{https://doi.org/10.1016/j.jnt.2013.05.003}; \href{https://arxiv.org/abs/1202.0199}{arXiv:1202.0199}. We use the numbering of the arXiv version.
\bibitem{stanton} D.~Stanton, \emph{On a conjecture of Cigler}, \href{https://arxiv.org/abs/1603.08583}{arXiv:1603.08583}, 2016.
\end{thebibliography}
\end{document}